\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,needspace}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks,pdftitle={Sharp chromatic bounds for partitions into three or more parts}]{hyperref}
\newcommand{\paperkeywords}{Chromatic number, vertex partitions,
  Erd\H{o}s--Lov\'asz Tihany conjecture, vertex-critical graphs}
\hypersetup{pdfauthor={Xiaolan Hu, Jifu Lin, Xinghui Zhao},
            pdfkeywords={\paperkeywords}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\sm}{\setminus}
\AddToHook{env/corollary/before}{\Needspace{7\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{8\baselineskip}}
\begin{document}

\begin{center}
{\LARGE\bfseries Sharp chromatic bounds for partitions\\[3pt] into three or more parts\par}
\bigskip
{\large Xiaolan Hu$^{1}$\quad Jifu Lin$^{2}$\quad Xinghui Zhao$^{3}$\par}
\medskip
{\small\itshape
$^{1}$School of Mathematics and Statistics, Central China Normal University, Wuhan 430079, China\\
$^{2}$School of Mathematical Sciences, East China Normal University, Shanghai 200241, China\\
$^{3}$School of Mathematical Sciences, South China Normal University, Guangzhou 510631, China\par}
\medskip
{\small
$^{1}$\href{mailto:xlhu@ccnu.edu.cn}{\texttt{xlhu@ccnu.edu.cn}}\qquad
$^{2}$\href{mailto:jifulin01@163.com}{\texttt{jifulin01@163.com}}\qquad
$^{3}$\href{mailto:xhzhao@m.scnu.edu.cn}{\texttt{xhzhao@m.scnu.edu.cn}}\par}
\smallskip
\end{center}

\begin{abstract}
Let $G$ be a $k$-chromatic graph with no $k$-clique.
The Erd\H{o}s--Lov\'asz Tihany conjecture asserted that for all
integers $s,t\ge2$ with $s+t=k+1$, $V(G)$ has a partition into
sets $A,B$ with $\chi(G[A])\ge s$ and $\chi(G[B])\ge t$.
Okechukwu disproved the conjecture for $s=2$. Lin, Hu and Zhao
subsequently constructed counterexamples for every fixed $s\ge2$
and all sufficiently large $t$.
In this paper, we prove that for $m\ge3$ and integers
$s_1,\ldots,s_m\ge2$ with $\sum_i s_i\le k+2$, $V(G)$ has a partition
into sets $V_1,\ldots,V_m$ with $\chi(G[V_i])\ge s_i$ for all $i$.
The bound is sharp for each list. We also give sharp bounds for
positive targets and characterize failure at sum $k+1$ for arbitrary graphs.

\medskip
{\raggedright\noindent\textit{Keywords.} \paperkeywords.\par}

\smallskip
\noindent\textit{MSC 2020.} Primary 05C15, secondary 05C35, 05C69.
\end{abstract}

\section{Introduction}\label{intro}

Erd\H{o}s~\cite[Problem~2]{Erdos} recorded the following question
of Lov\'asz in the proceedings of the 1966 Tihany colloquium.
Jensen and Toft~\cite[Problem~5.12]{JT} named it the
Erd\H{o}s--Lov\'asz Tihany conjecture
(\href{https://www.erdosproblems.com/628}{Erd\H{o}s Problem~628}).
Given integers $s,t\ge2$ and a graph $G$ with
$\omega(G)<\chi(G)=s+t-1$, must there be a set $X\subseteq V(G)$
such that
\[
               \chi(G[X])\ge s \qquad\text{and}\qquad
               \chi(G-X)\ge t\,?
\]
For a survey of results on the conjecture, see Song~\cite{Song}.

All graphs are finite and simple. Write $k=\chi(G)$ and $q=\omega(G)$
for the chromatic number and clique number of $G$, respectively.
For $X\subseteq V(G)$ put $\chi(X)=\chi(G[X])$ and
$G-X=G[V(G)\sm X]$. We take $\chi(\varnothing)=0$.

In an optimal coloring, the union of any $j$ color classes needs
exactly $j$ colors, or we could improve the coloring. For $k=s+t-1$,
the union $X$ of any $s$ classes satisfies $\chi(X)=s$ and $\chi(G-X)=t-1$.
The graph $K_k$ has too few vertices to meet both targets.

For $s=2$ the conjecture is equivalent to finding an edge $uv$ with
$\chi(G-\{u,v\})\ge k-1$, since every set of chromatic number at
least two contains an edge. For every sufficiently large $k$,
Okechukwu~\cite[Theorem~1.1 and Section~1.1]{Oke} constructed a graph
with $q<k$ in which $\chi(G-\{u,v\})=k-2$ for every edge $uv$.
In our earlier paper~\cite[Theorem~1]{LHZ}, we gave
counterexamples for every fixed $s\ge2$ and all sufficiently large
$t$ depending on $s$.

Can we delete the ends of two disjoint edges while losing at most
two colors? Equivalently, can we partition $V(G)$ into three parts
with targets $2,2,k-2$? We prove this for $q<k$ and $k\ge4$, even
in Okechukwu's examples. The targets now sum to $k+2$.

We say that $G$ \emph{admits} a list of positive integers
$(s_1,\ldots,s_m)$ if $V(G)$ has a partition into sets
$V_1,\ldots,V_m$ with $\chi(V_i)\ge s_i$ for every $i$.
It suffices to find disjoint sets meeting the targets, since we can
distribute the remaining vertices arbitrarily.

\Needspace{6\baselineskip}
\begin{theorem}\label{main}
Let $m\ge3$ and let $s_1,\ldots,s_m\ge2$ be integers.
Write $S=\sum_{i=1}^m s_i$. If
\[
                \omega(G)<\chi(G)\qquad\text{and}\qquad
                \chi(G)\ge S-2 ,
\]
then $G$ admits $(s_1,\ldots,s_m)$. For each such list, some graph
with $\omega(G)<\chi(G)=S-3$ fails to admit it.
\end{theorem}

\paragraph{Sharpness.}
Consider the graph $K_{S-6}\vee C_5$ of Brown and
Jung~\cite[Example (4.2)]{BJ}. Wang and Yu~\cite{WYalpha} also used
this construction for two parts. Here $K_0$ is empty, and the join
adds all edges between its two factors. Chromatic numbers and
clique numbers add across a join. The graph has chromatic number
$S-3$, clique number $S-4$ and only $S-1$ vertices. Any partition
meeting the targets needs at least $S$ vertices.

In particular, for fixed $m\ge3$ and $k\ge2m-2$, the largest
guaranteed sum is $k+2$. The graph $K_{k-3}\vee C_5$ rules out
every list of sum $k+3$. Taking $k=mt-3$ with $t\ge3$ gives
failures even when all $m$ targets are equal and arbitrarily large.

Some cases of Theorem~\ref{main} follow from earlier results.
Brown and Jung~\cite[Theorem 1]{BJ} proved that a graph with $q<k$
and $k>4$ contains at least $\lfloor(k+2)/3\rfloor$ vertex-disjoint
odd cycles. This gives Theorem~\ref{main} when every target is three,
since a graph needs at least three colors exactly when it contains an
odd cycle. Their Lemma~(3.1) also gives $(3,3,k-4)$ when $k\ge7$
and $q\in\{k-1,k-2\}$. To handle larger targets, one cannot simply
group the cycles. Their union may still need only three colors.

Suppose $q<k=s+t-1$ and $2\le s\le t$. Kostochka and
Stiebitz~\cite{KS} proved that if $G$ is the line graph of a
multigraph, then $G$ contains an $s$-clique $Q$ with $\chi(G-Q)\ge t$.
Balogh, Kostochka, Prince and Stiebitz~\cite{BKPS} extended this
result to quasi-line graphs. They also proved the Tihany conjecture
for graphs of independence number two.

For line graphs of multigraphs, Wang and Yu~\cite{WY} raised the
bound on $\chi(G-Q)$ to $t+1$ for $s\ge4$. Lv and Li~\cite{LL}
obtained a partition with targets $(s,t+2)$ for $s\ge7$.
The result of Wang and Yu gives $(a,b,c)$ in this class when
$4\le a\le b\le c$ and $k=a+b+c-2$. Indeed, taking $s=a$ and
$t=b+c-1$ leaves at least $b+c$ colors in $G-Q$, so we can
group the color classes of $G-Q$ to meet $b$ and $c$.
Our proof for general graphs uses no two-part splitting theorem.

\paragraph{Proof idea.}
It suffices to consider three targets $2\le a\le b\le c$, since
we can split the last part further by grouping color classes.
We seek disjoint sets $A,B$ meeting the targets $a,b$ such that
$\chi(A\cup B)\le a+b-2$. This leaves at least $c$ colors for
the third part. In a counterexample, no such pair exists.
We show that this forces $q<a$ and that the vertices $x$ with
$\chi(N(x))\ge a-1$ form a clique, where $N(x)$ is the open
neighborhood of $x$. These two facts allow us to exchange a
vertex in a smallest $b$-chromatic induced subgraph and obtain
a contradiction.

Section~\ref{exchange} proves Theorem~\ref{main}.
In Section~\ref{one} we consider lists of at least three positive
targets of sum $k+1$, allowing $q=k$. If $a$ is the smallest target,
the list fails precisely when all inclusion-minimal $a$-chromatic
induced subgraphs lie in a common clique. In Section~\ref{positive}
we return to $q<k$ and consider positive targets of sum $k+2$.
Every list of length at least five is attainable. For four parts
we characterize the graphs that fail to admit $(1,1,1,k-1)$, the
only possible exception up to order. Such graphs exist exactly
when $k\ge6$.

\section{Proof of the main theorem}\label{exchange}

Order the targets so that $s_1\le\cdots\le s_m$. It suffices to
find a partition for the three targets
\[
             a=s_1,\qquad b=s_2,\qquad c=\sum_{i=3}^{m}s_i .
\]
Indeed, in an optimal coloring of the last part we can assign
$s_i$ classes to each target $s_i$ with $i\ge3$. We may distribute
any extra classes arbitrarily. We have $2\le a\le b\le c$ and
$k\ge a+b+c-2$.

Throughout this section suppose, for a contradiction, that $q<k$
and $G$ fails to admit $(a,b,c)$.
For all disjoint sets $A,B$ we then have
\begin{equation}\label{cost}
  \chi(A)\ge a,\quad\chi(B)\ge b
        \quad\Longrightarrow\quad \chi(A\cup B)\ge a+b-1 .
\end{equation}
Indeed, if $\chi(A\cup B)\le a+b-2$, then coloring the union and
its complement separately gives $\chi(G-(A\cup B))\ge k-(a+b-2)\ge c$.
We will often contradict~\eqref{cost} by regrouping the vertices of
$A\cup B$ before coloring them.

For $p\ge1$, a set $P$ is \emph{$p$-critical} if $\chi(P)=p$ and
$\chi(P\sm\{v\})=p-1$ for every $v\in P$. Every set needing at
least $p$ colors contains a $p$-critical subset. Take an
inclusion-minimal such subset and use the fact that deleting one
vertex lowers the chromatic number by at most one. In an optimal
coloring of a critical set we can make any specified vertex a
singleton class by coloring the rest first. Removing a nonempty
independent set from a $p$-critical set leaves exactly $p-1$ colors,
since we can put it back in one color.

A vertex meets the first target together with its neighbors
precisely when it belongs to
\[
                R=\{x\in V(G):\chi(N(x))\ge a-1\}.
\]
We defer the proof of the following lemma.

\begin{lemma}\label{structure}
Under the above assumptions, \textup{(i)} $q<a$ and
\textup{(ii)} $R$ is a clique.
\end{lemma}

By \textup{(i)}, every $b$-critical set contains two nonadjacent
vertices. By \textup{(ii)}, at least one of them has a neighborhood
that needs at most $a-2$ colors. We will replace this vertex.

Peng and Wu~\cite[Section 5]{PW} maximize the number of edges in
a smallest four-chromatic set for a two-part problem. Here we
keep all universal vertices and increase the degree of one other
vertex. A vertex is \emph{universal in $X$} if it belongs to $X$
and is adjacent to every other vertex of $X$.

\begin{proof}[Proof of Theorem~\ref{main} assuming Lemma~\ref{structure}]
Consider all sets $X$ of minimum order with $\chi(X)\ge b$.
Each is $b$-critical and none is a clique since $q<a\le b$.
Among pairs $(X,x)$ with $x\in X$ nonuniversal in $X$, first
maximize the number of universal vertices in $X$. Among the
remaining pairs prefer $x\in R$ if possible. Finally maximize
$|N(x)\cap X|$.

Choose $y\in X\sm\{x\}$ nonadjacent to $x$. Then $y\notin R$.
Indeed, if $y\in R$, Lemma~\ref{structure}\textup{(ii)} gives
$x\notin R$, so $(X,y)$ would have been preferred to $(X,x)$.
It follows that
\[
  \chi\bigl(V(G)\sm(X\cup N(y))\bigr)
       \ge k-b-(a-2)\ge c\ge a .
\]
Choose an $a$-critical set $A$ there. In particular, $y$ has
no neighbor in $A$.

We show that each $v\in A$ can replace $y$ in $X$.
Let $I\subseteq X$ be independent with no edges to $A$.
For every $v\in A$, the set $(A\sm\{v\})\cup I$ needs at most
$a-1$ colors. Thus~\eqref{cost} gives
\[
 a+b-1\le\chi(A\cup X)
        \le (a-1)+\chi\bigl((X\sm I)\cup\{v\}\bigr).
\]
Hence $(X\sm I)\cup\{v\}$ needs at least $b$ colors.
By minimality of $|X|$ it has at least $|X|$ vertices, so $|I|\le1$.

Taking $I=\{y\}$ shows that $X_v=(X\sm\{y\})\cup\{v\}$ is
another minimum set for every $v\in A$. If $x$ had no neighbor
in $A$, the set $I=\{x,y\}$ would contradict $|I|\le1$.

Every universal vertex $u$ of $X$ differs from $y$ and remains
universal in $X\sm\{y\}$. Its color class is therefore a singleton
in any optimal $(b-1)$-coloring of $X\sm\{y\}$. If $u$ were
nonadjacent to some $v\in A$, giving $v$ this color would yield
a $(b-1)$-coloring of $X_v$. Thus $u$ remains universal in every
$X_v$.

Choose $v\in A\cap N(x)$. Since $q<b$, the set $X_v$ is not a
clique. It retains all universal vertices of $X$ and cannot gain
any by our first choice. Thus $x$ remains nonuniversal.
Its membership in $R$ is unchanged, while
$|N(x)\cap X_v|=|N(x)\cap X|+1$. This contradicts our last choice.

This proves the three-part case. Splitting the last part gives the
general case, and Section~\ref{intro} proves sharpness.
\end{proof}

We turn to the proof of Lemma~\ref{structure}. Two disjoint sets
are \emph{completely joined} if all edges between them are present.
Their chromatic numbers then add. Our first observation is that
\eqref{cost} forces certain critical sets to be completely joined.

\begin{lemma}\label{share}
Let $U\subseteq N(x)$ be $(a-1)$-critical.
\begin{enumerate}
\item[\textup{(i)}] If $B$ is a $b$-critical set of vertices distinct
from and nonadjacent to $x$, then $U$ and $B$ are completely joined.
\item[\textup{(ii)}] Let $y\ne x$ be nonadjacent to $x$ and suppose
$\chi(V(G)\sm N(y))\le b-1$. Then $N(y)\sm U$ contains a $b$-critical
set. Every such set $B$ is completely joined to $U$. If $B$ is
not a clique, then $U\subseteq N(y)$ as well.
\end{enumerate}
\end{lemma}
\begin{proof}
In \textup{(ii)} we can choose $B$ because
\[
          \chi(N(y)\sm U)\ge k-(b-1)-(a-1)\ge c\ge b.
\]
In both cases $B$ is disjoint from $U\cup\{x\}$.

Suppose that $u\in U$ and $v\in B$ are nonadjacent. Color $U$ and
$B$ optimally with $u$ and $v$ as singleton classes. Use the same
color for $u$ and $v$ and keep all other colors distinct between
the two sets. This uses $a+b-2$ colors. Take a second color class
$T$ of $B$, which exists since $b\ge2$.

In \textup{(i)}, give $x$ the color of $T$. This violates~\eqref{cost}
for $U\cup\{x\}$ and $B$. In \textup{(ii)}, discard $T$ and give
$x,y$ its color. These vertices are nonadjacent and $y\notin U\cup B$.
Since $y$ is adjacent to all of $B$, the set $(B\sm T)\cup\{y\}$
needs $b$ colors. Together with $U\cup\{x\}$ this again
violates~\eqref{cost}. Thus $U$ and $B$ are completely joined.

For the last assertion in \textup{(ii)}, take nonadjacent $v,w\in B$. Deleting
the independent pair $\{v,w\}$ from $B$ leaves exactly $b-1$ colors.
Consequently the disjoint sets
\[
              U\cup\{v\},\qquad (B\sm\{v,w\})\cup\{y\}
\]
need $a$ and $b$ colors, respectively. If $y$ is nonadjacent to
some $u\in U$, color $U$ with $u$ alone in its class and give $y$ the
color of $u$. Color $B\sm\{w\}$ with $b-1$ fresh colors.
This colors the union of the two displayed sets with $a+b-2$ colors,
contrary to~\eqref{cost}.
\end{proof}

We next show that a maximum clique can supply colors for two
classes of a disjoint critical set. The two classes may use
several different colors of the clique.

\begin{lemma}\label{absorb}
Let $Q$ be a maximum clique of a graph $F$ and let $F-Q$ be nonempty.
Then
\[
                  \chi(F-Q)\ge\chi(F)-|Q|+1 .
\]
If $D$ is a $d$-critical set in $F-Q$ and $d\ge2$, then
\[
                  \chi(F[Q\cup D])\le |Q|+d-2 .
\]
\end{lemma}
\begin{proof}
Give $Q$ distinct colors. For a vertex outside $Q$, call the colors
of its nonneighbors in $Q$ \emph{available}. Each such vertex has
at least one available color, since $Q$ is maximum. In an optimal
coloring of $F-Q$ with fresh colors, we can therefore recolor one
entire class with available colors. This proves the first bound.

To recolor two classes of $D$, choose a vertex $v\in D$ with only
one available color in $Q$ if one exists. Otherwise choose any $v$.
In an optimal coloring of $D$ make $v$ a singleton and take another
class $T$. Give $v$ an available color in $Q$. A vertex of $T$
could lose its last choice only if it is adjacent to $v$ and had
just that color available. By the choice of $v$, this would also be
the only choice for $v$. The two vertices could then replace the
corresponding vertex of $Q$ and enlarge the clique. Thus every vertex
of the independent set $T$ can use a color of $Q$. Only the other
$d-2$ classes need fresh colors.
\end{proof}

Stiebitz~\cite{Sti} showed that every connected counterexample to
the Tihany conjecture with $s\le t$ has $q<t$. For three targets
we will bound $q$ by $a-1$, where $a$ is the smallest target.
We first exclude disjoint cliques of orders $a$ and $b$.

\begin{lemma}\label{disjoint}
There are no disjoint cliques of orders $a,b$ in $G$.
In particular, $q\le a+b-1$.
\end{lemma}
\begin{proof}
For any disjoint cliques $P,D$ of orders at least $a,b$, respectively,
there cannot be two vertex-disjoint nonedges between them. Otherwise
take $a$ and $b$ vertices on the respective sides including the four
ends, and share a color on each nonedge, contradicting~\eqref{cost}.
The cross nonedges form a bipartite graph whose edges pairwise
intersect. If there are at least two edges, every edge contains
their common endpoint, since the graph has no triangle. Thus $P\cup D$
contains a clique of order at least $|P|+|D|-1$.

We adapt the exchange in Brown and Jung~\cite[Lemma (3.5)]{BJ}.
Let $F$ be an induced subgraph of $G$ with $b\le\omega(F)<\chi(F)$ and let
$Q$ be a maximum clique of $F$. For $p\in\{a,b\}$ choose a $p$-clique
$P$ minimizing $|P\cap Q|$. Then
\begin{equation}\label{remove}
                     \chi(F-P)\ge\chi(F)-p+1 .
\end{equation}
Indeed, $P$ meets $Q$ since otherwise $P\cup Q$ contains a clique of
order at least $p+|Q|-1>|Q|$. If the bound fails, coloring $P$ separately forces
$\chi(F-P)=\chi(F)-p$. By Brown and Jung~\cite[Corollary (2.2)]{BJ},
at least $\chi(F)-p$ vertices of $F-P$ are adjacent to all of $P$.
Those in $Q$ form a clique together with $P$, so at most $|Q|-p$
of them lie in $Q$. Since $\chi(F)>|Q|$, one lies outside $Q$.
Replacing a vertex of $P\cap Q$ by this common neighbor gives a
$p$-clique meeting $Q$ in one fewer vertex, a contradiction.

Now suppose disjoint $a$- and $b$-cliques exist. Their union
contains a clique of order at least $a+b-1$, so $q\ge a+b-1$.
Fix a maximum clique $Q$ of $G$ and
choose an $a$-clique $A$ minimizing $|A\cap Q|$. Put $J=G-A$.
We have $|Q\sm A|\ge b$. This is immediate for $q\ge a+b$.
If $q=a+b-1$, one of the given cliques contains a vertex outside
$Q$. An $a$-subset of that clique containing the vertex shows
that $|A\cap Q|\le a-1$.

Thus $\omega(J)\ge b$. Applying~\eqref{remove} in $G$ with $p=a$
gives $\chi(J)\ge k-a+1\ge b+c-1$.
If $\omega(J)=\chi(J)$, then $A$ and a maximum clique of $J$
together contain a clique of order at least $a+\chi(J)-1\ge k$,
contrary to $q<k$. Hence
$\omega(J)<\chi(J)$. Applying~\eqref{remove} in $J$ with $p=b$
gives a $b$-clique $D$ with $\chi(J-D)\ge\chi(J)-b+1\ge c$.
Thus $A,D,V(J)\sm D$ give the required partition, a contradiction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{structure}\textup{(i)}]
Suppose $q\ge a$ and fix a maximum clique $Q$.

For every $y\in Q$ we have $\chi(V(G)\sm N(y))\le b-1$.
Otherwise, since $y$ is isolated in $V(G)\sm N(y)$ and $b\ge2$,
there is a $b$-critical set $B$ of vertices distinct from and
nonadjacent to $y$. Lemma~\ref{share}\textup{(i)} joins $B$ completely
to every $(a-1)$-subset of $Q\sm\{y\}$. These subsets cover
$Q\sm\{y\}$, so an edge of $B$ could replace $y$ and enlarge $Q$.

Let $K$ be an $a$-clique, and suppose $x\in K\sm Q$ is nonadjacent
to $y\in Q$. Put $U=K\sm\{x\}$. By the bound just proved and
Lemma~\ref{share}\textup{(ii)}, there is a $b$-critical set
$B\subseteq N(y)\sm U$ completely joined to $U$. Since
$x\notin N(y)$, the set $B$ is disjoint from $K$ and hence cannot
be a clique by Lemma~\ref{disjoint}. Lemma~\ref{share}\textup{(ii)}
now gives $U\subseteq N(y)$. Thus $y$ is adjacent to every other
vertex of $K$, and $U\cup\{y\}$ is an $a$-clique completely
joined to $B$.

We use this observation to show that every $a$-clique lies in $Q$.
Give each $y\in Q$ its own color. Each vertex outside $Q$ has
a nonneighbor in $Q$, since $Q$ is maximum. Assign it the color of
any such nonneighbor. This assignment is proper on every $a$-clique
$K$. Indeed, if $x\in K\sm Q$ has the color of $y\in Q$, then
$y\notin K$ and $y$ is adjacent to every vertex of $K\sm\{x\}$.
None of these vertices can have the color of $y$.

If some $a$-clique $K$ meets $V(G)\sm Q$, take $x\in K\sm Q$
and a nonneighbor $y\in Q$ of $x$. As shown above,
$(K\sm\{x\})\cup\{y\}$ is an $a$-clique completely joined to
a $b$-critical set. Every edge of their union lies in an $a$-clique,
since we can add $a-2$ other vertices of the joined clique to its
two ends. Our assignment is therefore proper on this union.
The join needs $a+b$ colors, whereas $q\le a+b-1$ by
Lemma~\ref{disjoint}. This contradiction shows that every
$a$-clique lies in $Q$.

Now $G-Q$ is nonempty since $q<k$. Lemma~\ref{absorb} gives
$\chi(G-Q)\ge k-q+1\ge c$. Choose a $b$-critical set $B$ there
and an $a$-subset $A$ of $Q$. Any larger clique in $G[A\cup B]$
would contain an $a$-clique meeting $B$, which we just ruled out.
Thus $A$ is maximum in $G[A\cup B]$. The second part of
Lemma~\ref{absorb} gives $\chi(A\cup B)\le a+b-2$,
contrary to~\eqref{cost}.
\end{proof}

Since $k\ge4$, the graph $G$ has an edge. Thus $q<a$ already
rules out $a=2$. For $a\ge3$, it remains to show that $R$ is a
clique. We first exclude the complete joins forced by
Lemma~\ref{share}.

\begin{lemma}\label{nojoin}
An $(a-1)$-critical set $U\subseteq N(x)$ cannot be completely joined
to a disjoint $b$-critical set $B$.
\end{lemma}
\begin{proof}
Suppose such a join exists. Let $Q$ be a maximum clique of $G[U]$
and put $r=|Q|$. Since $Q\cup\{x\}$ is a clique, Lemma~\ref{structure}\textup{(i)}
gives $r\le a-2$. In particular, $U\sm Q$ is nonempty.
Lemma~\ref{absorb} in $G[U]$ gives
$\chi(U\sm Q)\ge (a-1)-r+1=a-r$. Take an $(a-r)$-critical set
$D$ there. Since $a-r\ge2$, the same lemma gives
\[
                       \chi(Q\cup D)\le r+(a-r)-2=a-2 .
\]
Split an optimal coloring of $B$ into groups $B_1,B_2$ of
$a-r$ and $b-a+r$ classes. Both numbers are positive since
$1\le r\le a-2$ and $b\ge a$. The complete join gives
\[
   \chi(Q\cup B_1)=r+(a-r)=a,\qquad
   \chi(D\cup B_2)=(a-r)+(b-a+r)=b .
\]
Their union needs at most $(a-2)+b$ colors, violating~\eqref{cost}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{structure}\textup{(ii)}]
For any $x\in R$, choose an $(a-1)$-critical set $U\subseteq N(x)$.
If $\chi(V(G)\sm N(x))\ge b$, then, since $x$ is isolated there
and $b\ge2$, we can find a $b$-critical set outside $N(x)\cup\{x\}$.
Lemma~\ref{share}\textup{(i)} joins it completely to $U$, contrary
to Lemma~\ref{nojoin}. Thus $\chi(V(G)\sm N(x))\le b-1$ for every
$x\in R$.

If $x,y\in R$ are distinct and nonadjacent, the bound for $y$
allows us to apply Lemma~\ref{share}\textup{(ii)} with the set $U$
chosen for $x$. Again we obtain a complete join forbidden by
Lemma~\ref{nojoin}.
\end{proof}

\section{One extra color without a clique restriction}\label{one}

For two targets of sum $k+1$, Okechukwu~\cite[Theorem 8.3]{Oke}
gives a criterion in terms of optimal colorings when both targets
are at least two. With at least three parts, failure depends only
on the smallest target. We allow $q=k$ and targets equal to one.
Let $U_a$ be the union of all $a$-critical sets in $G$.

\begin{theorem}\label{criterion}
Let $m\ge3$, $1\le s_1\le\cdots\le s_m$ and $\sum_i s_i=k+1$.
Put $a=s_1$. The following are equivalent.
\begin{enumerate}
\item[\textup{(i)}] $G$ does not admit $(s_1,\ldots,s_m)$.
\item[\textup{(ii)}] $U_a$ is a clique.
\item[\textup{(iii)}] There is a clique $Q$ such that $\chi(X)=|X\cap Q|$
whenever $X\subseteq V(G)$ and $\chi(X)\ge a$.
\end{enumerate}
In this case $Q=U_a$ is the unique maximum clique and has order $k$.
\end{theorem}

\begin{proof}
Suppose the list fails. Put $b=s_2$, so $a+b\le k$.
Disjoint sets meeting $a,b$ must together need at least $a+b$
colors. Otherwise their deletion leaves at least $k+1-a-b$ colors,
enough for all remaining targets by grouping color classes.

It follows that any disjoint $a$-critical and $b$-critical sets
form a clique. Indeed, the two sets are completely joined, since
otherwise two nonadjacent vertices on opposite sides could share
a color after we make both singleton classes. Suppose one set $P$
contains a nonadjacent pair $x,x'$. Choose $y$ in the other set
$D$. Consider the disjoint sets
\[
             (P\sm\{x,x'\})\cup\{y\},\qquad
             (D\sm\{y\})\cup\{x\}.
\]
Deleting the independent pair costs exactly one color. By the
complete join, the new sets therefore need $\chi(P)$ and $\chi(D)$
colors, respectively. Yet their union is $(P\sm\{x'\})\cup D$,
which needs only $a+b-1$ colors, a contradiction.

Fix a maximum clique $Q$ and let $X$ be any $a$-critical set.
The graph $G-X$ needs at least $k-a\ge b$ colors, so it contains
a $b$-critical set. Together with $X$ this set forms a clique.
In particular, $X$ is an $a$-clique and $q\ge a+b$. Hence
$|Q\sm X|\ge b$. Each $b$-subset of $Q\sm X$ is $b$-critical
and thus forms a clique with $X$. It follows that $Q\cup X$ is
a clique, so $X\subseteq Q$. This proves \textup{(ii)}.

Now assume \textup{(ii)} and set $Q=U_a$. If $\chi(X)\ge a$,
then $X$ contains an $a$-critical set, so $|X\cap Q|\ge a$.
Keep $X\sm Q$ and any $a-1$ vertices of $X\cap Q$. The retained
set contains no $a$-critical set, so it needs at most $a-1$ colors. Restoring
the other vertices one at a time gives $\chi(X)\le |X\cap Q|$.
The clique $X\cap Q$ gives equality, proving \textup{(iii)}.

Finally, \textup{(iii)} gives $|Q|=k$ by taking $X=V(G)$.
A partition meeting the targets would use at least $k+1$ vertices
of $Q$, proving \textup{(i)}. Every $a$-critical set meets $Q$
in an $a$-clique and hence lies in $Q$ by criticality. Since every
maximum clique is covered by its $a$-subsets, all of which are
$a$-critical, $Q=U_a$ is the unique maximum clique.
\end{proof}

Thus if $q<k$, every positive list of length at least three and sum
at most $k+1$ is attainable. Two further consequences apply to
arbitrary graphs.

\begin{corollary}\label{test}
Under the hypotheses of Theorem~\ref{criterion}, fix any maximum
clique $Q$. The list is attainable if and only if
$\chi((V(G)\sm Q)\cup T)\ge a$ for some $T\subseteq Q$ with
$|T|\le a-1$.
\end{corollary}
\begin{proof}
By Theorem~\ref{criterion} the list is attainable exactly when
some $a$-critical set $X$ meets $V(G)\sm Q$. Then $T=X\cap Q$
has size at most $a-1$, since $X$ contains no proper $a$-clique.
Conversely, an $a$-critical subset of $(V(G)\sm Q)\cup T$ cannot
lie entirely in $T$.
\end{proof}

\begin{corollary}\label{balanced}
For $k\ge2$, a graph admits all positive lists of length at least
three and sum $k+1$ if and only if it admits
\[
   \left(\left\lfloor\frac{k+1}{3}\right\rfloor,
         \left\lfloor\frac{k+2}{3}\right\rfloor,
         \left\lfloor\frac{k+3}{3}\right\rfloor\right).
\]
\end{corollary}
\begin{proof}
The displayed triple has sum $k+1$, so necessity is immediate.
If any list fails, its smallest entry is at most $\lfloor(k+1)/3\rfloor$.
The same clique in Theorem~\ref{criterion}\textup{(iii)} then
certifies failure of the displayed triple.
\end{proof}

\section{Positive targets of sum \texorpdfstring{$k+2$}{k+2}}\label{positive}

We return to graphs with $q<k$ and allow targets equal to one.
For four or more parts, only one list can fail at sum $k+2$.

\begin{theorem}\label{many}
Let $q<k$ and let $s_1,\ldots,s_m$ be positive integers of sum $k+2$.
If $m\ge5$, then $G$ admits the list. If $m=4$, the only list
that can fail, up to order, is $(1,1,1,k-1)$. This list is guaranteed
for $k\le5$ and can fail for every $k\ge6$.
\end{theorem}

We first describe the obstruction to $(1,1,1,k-1)$ in terms of
matchings in the complement.
Write $\overline G$ and $\alpha(G)$ for the complement and
independence number of $G$. A graph is \emph{vertex-critical}
if every vertex deletion lowers its chromatic number. A graph of
order at least five is \emph{$3$-factor-critical} if after any
three vertex deletions it has a perfect matching~\cite{Favaron}.

\begin{proposition}\label{exception}
Suppose $q<k$. Then $G$ fails to admit $(1,1,1,k-1)$ if and only
if both of the following conditions hold.
\begin{enumerate}
\item[\textup{(i)}] $G$ is vertex-critical and $\alpha(G)=2$.
\item[\textup{(ii)}] Every nonsingleton component of $\overline G$
is $3$-factor-critical.
\end{enumerate}
\end{proposition}

\begin{proof}
The list is attainable exactly when deleting some three vertices
lowers $k$ by at most one. An independent triple would suffice.
If deleting one vertex preserves $k$, the remaining graph still
contains two nonadjacent vertices since $q<k$. Deleting both of
them costs at most one more color. Since $G$ is noncomplete,
failure implies \textup{(i)}.

Assume \textup{(i)}. Distinct components of $\overline G$ are
completely joined in $G$, so each induces a vertex-critical graph
in $G$. Let $D$ be a nonsingleton component of $\overline G$, put
$F=G[V(D)]$ and write $h=\chi(F)$. Since $F$ is noncomplete and vertex-critical,
$h\ge3$. Indeed, the only $1$- and $2$-critical graphs are $K_1$
and $K_2$. Gallai's theorem~\cite{Gallai,Stehlik} gives $|V(D)|\ge2h-1$,
since $F$ is vertex-critical and $\overline F=D$ is connected.
After deleting a vertex we can color the rest of $F$ with $h-1$
colors, each used at most twice. Thus $|V(D)|=2h-1$.

If three deletions meet more than one component, at least two colors
are lost by criticality and additivity. If all three are in $D$,
the $2h-4$ remaining vertices there can be colored in $G$ with
$h-2$ colors exactly when they can be paired into nonedges of $G$.
This is a perfect matching in what remains of $D$. Hence, under
\textup{(i)}, every triple costs at least two colors exactly when
\textup{(ii)} holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]
Whenever we can divide the targets into three groups of sum at
least two each, we apply Theorem~\ref{main} to the three sums and
split the resulting parts by grouping color classes.
For four targets, keep the two largest and merge the other two.
This works unless the three smallest targets are all one.
For five targets, keep the largest if it is at least two and pair
the other four. If all five equal one, then $k=3$ and $G$ is
triangle-free. It contains an odd cycle of length at least five,
so it has enough vertices. For $m\ge6$ take any three groups of at
least two targets each.

It remains to consider $(1,1,1,k-1)$. Suppose this list fails.
Take a nonsingleton component $D$ of $\overline G$, which exists
since $q<k$. As above, $|V(D)|=2h-1\ge5$ for $h=\chi(G[V(D)])$.
Every vertex of $D$ has degree at least four. Otherwise deleting
three other vertices including all its neighbors would isolate it,
contrary to Proposition~\ref{exception}\textup{(ii)}.

Since $\alpha(G)=2$, the graph $D$ is triangle-free. The ends of
any edge $uv$ of $D$ thus have disjoint independent neighborhoods.
Delete three vertices of $N_D(u)$. By Proposition~\ref{exception},
a perfect matching remains. Each of its $h-2$ edges covers at most
one vertex of $N_D(v)$, and all of $N_D(v)$ survives. Hence
\[
                      h-2\ge |N_D(v)|\ge4 ,
\]
so $k\ge h\ge6$.

Conversely, fix $k\ge6$. Place $2k-1$ vertices in cyclic order
and join two distinct vertices if their distance along the shorter
arc is at most $k-3$.
An independent triple would give three gaps of total length at
least $3(k-2)>2k-1$. Thus each color class has at most two vertices
and the graph needs at least $k$ colors.

After any one or three deletions, pair opposite vertices among the
$2j$ remaining vertices in cyclic order. Each original arc between
partners has at least $j\ge k-2$ steps. Thus every pair is independent,
and exactly $j$ colors suffice. One deletion gives $j=k-1$, so
restoring that vertex gives a $k$-coloring. Any three deletions
give $j=k-2$, ruling out the exceptional list.

Finally, $k-2$ consecutive vertices form a clique. Label any vertex
$0$ and use indices modulo $2k-1$. Its neighbors split into the
$k-3$ nonadjacent pairs $\{i,i-(k-2)\}$ for $1\le i\le k-3$.
A clique through $0$ uses at most one vertex from each pair.
Hence the clique number is $k-2$.
\end{proof}

For three parts, the same cyclic graph excludes $(1,2,k-1)$, since
the first two parts together would use at least three vertices.
More generally,
a $(1,b,c)$-partition gives a $(b,c)$-partition by adding the first
part to the second. Thus the examples in~\cite[Theorem 1]{LHZ}
also exclude $(1,b,c)$
for each fixed $b\ge2$ and every sufficiently large $c$ at $k=b+c-1$.

\begin{corollary}\label{threshold}
For $k\ge3$ and $3\le m\le k+2$, let $f_m(k)$ be the largest integer
$S$ such that every graph with $\omega(G)<\chi(G)=k$ admits every
positive list of length $m$ and sum at most $S$. Then
\[
 f_m(k)=
 \begin{cases}
  k+1 & \text{if }m=3\text{ or if }m=4\text{ and }k\ge6,\\
  k+2 & \text{otherwise}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Theorem~\ref{criterion} guarantees all lists of sum $k+1$.
For $m\ge4$, Theorem~\ref{many} settles sum $k+2$.
For $m=3$, the graph $K_{k-3}\vee C_5$ is vertex-critical because
each nonempty factor is vertex-critical. Hence it fails $(1,1,k)$.
The same graph has only $k+2$ vertices, ruling out sum $k+3$ for every $m$.
\end{proof}

\section*{Declaration of generative AI use}
Generative AI tools were used to assist in exploring proof strategies,
simplifying proofs, and drafting and revising this manuscript.

\end{document}